\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{mathtools,amssymb,amsfonts}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\usepackage{aliascnt}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{
  pdftitle={Counterexamples to Makeev's regular-simplex conjecture in every dimension d > 3},
  pdfauthor={},
  pdfsubject={Constant width, universal covers, and the root system of type A}
}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\Orth}{\mathcal O_d}
\newcommand{\Pol}{\mathcal P_d}
\newcommand{\Exc}{\mathcal E}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\DeclareMathOperator{\Span}{span}
\title[Counterexamples to Makeev's regular-simplex conjecture]
{Counterexamples to Makeev's regular-simplex conjecture\\
in every dimension $d>3$}
\author{Yizhen Chen}
\date{September 4, 2026. Revised December 30, 2026}

\begin{document}
\begin{abstract}
We disprove Makeev's conjecture in every dimension $d>3$.
The conjecture, stated by Kuperberg as Conjecture~1 in
\emph{Circumscribing constant-width bodies with polytopes}, asks
whether every body of constant width can be circumscribed by a
polytope similar to the polar of the difference body of a regular
simplex. For each $d>3$ we obtain a counterexample of width one
by perturbing the support function of a ball. The perturbation
is an odd polynomial of degree at most $3d(d+1)-3$ that agrees
with no linear functional on any orthogonal image of the normalized
$A_d$ root system. A circle symmetry and a dimension count handle
all placements except those with a root in one of two distinguished
planes. For these placements we give a direct calculation using
an invariant cubic and an invariant quintic. This work was generated by GPT 6 Astra.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}

We disprove Makeev's conjecture \cite{Makeev1994}, as stated by
Kuperberg \cite[Conjecture~1]{Kuperberg1999}, in every dimension $d>3$.
Given a regular $d$-simplex $\Delta$, Makeev asked whether every
convex body of constant width in $\R^d$ can be circumscribed by a
polytope similar to $(\Delta-\Delta)^\circ$, the polar of its
difference body. Circumscription means that the polytope contains
the body and every facet touches it.

Scale this polytope so that opposite facets are one unit apart,
and denote it by $C_d$. If a similar copy circumscribes a body of
width one, each pair of opposite facets lies in parallel supporting
hyperplanes one unit apart. This forces the copy to be congruent
to $C_d$. Conversely, if a congruent copy contains such a body,
the body must touch both facets of every pair.

\begin{theorem}\label{thm:cover}
For every integer $d>3$ there exists a convex body of constant
width one in $\R^d$ that no congruent copy of $C_d$ contains,
even when reflections are allowed. In particular, $C_d$ is not a
universal cover for sets of diameter one.
\end{theorem}

\subsection{Prior work}
P\'al~\cite{Pal1920} proved that the regular hexagon $C_2$ covers
every planar set of diameter one up to a rigid motion.
The corresponding result for the rhombic dodecahedron $C_3$ was
proved by Makeev~\cite[Corollary~1]{Makeev1998},
Kuperberg~\cite{Kuperberg1999} and Hausel, Makai and
Sz\H{u}cs~\cite[Theorem~3]{HMS2000}. Kuperberg also showed that
the homological count of circumscribing copies vanishes for $d>3$.
A vanishing count leaves open whether such a copy always exists.

The polytope $C_d$ has one pair of facets for each edge direction of
$\Delta$, hence $d(d+1)/2$ pairs. Makeev~\cite{Makeev1982} proved
that any centrally symmetric polytope circumscribed about a ball
of diameter one can be a universal cover only if it has at most
this many pairs. Chen~\cite[Theorem~4 and Proposition~13]{Chen2026}
constructed universal covers attaining the bound and reproduced
Makeev's dimension argument for the upper bound. This settles
Makeev's separate conjecture that the bound is sharp.

The choice of directions matters even in dimension three. Chen
showed that the regular dodecahedron, which also has six pairs of
facets, fails to be a universal cover when scaled to circumscribe
a ball of diameter one~\cite[Theorem~2(i)]{Chen2026}. For two
other configurations in dimensions seven and twenty-three, Chen
used odd polynomials invariant under rotations in a plane to
rule out covering~\cite[proof of Theorem~2(ii)]{Chen2026}.

\subsection{Idea of the proof}
We use the support-function formulation of Kuperberg
\cite[Proposition~1]{Kuperberg1999}. To disprove the conjecture it
suffices to find a smooth odd function on the unit sphere whose values
on the unit edge directions of \emph{every} rotated or reflected
simplex fail to agree with a linear functional. There are as many
equations as free parameters, since
\[
 \underbrace{\frac{d(d+1)}2}_{\text{edge directions}}
   =\underbrace{\frac{d(d-1)}2}_{\text{orthogonal placement}}
    +\underbrace{d}_{\text{linear functional}}.
\]
Thus the dimension count that rules out larger numbers of facet
pairs gives no conclusion here.

We choose functions invariant under a circle that rotates two
orthogonal planes at speeds one and two. Any solution would then
belong to a one-parameter family. The difficulty is that edge
directions on the same circle orbit impose fewer independent
conditions. In \Cref{sec:generic} we use quadratic forms on the
simplex to bound the dimension of the placements for which these
coincidences occur.

When an edge direction lies in one of the two planes, its orbit
contains its negative, so every odd invariant function vanishes
there. For these exceptional placements we use the infinitesimal
rotation to obtain a necessary condition for agreement. In
\Cref{sec:cubic,sec:exceptional} we exploit this condition to
eliminate all exceptional placements by adding a small multiple of
a quintic to a cubic. Compactness allows us to perturb the resulting
polynomial once more and apply the dimension count.

\section{From circumscription to polynomial agreement}\label{sec:geometry}

\begin{definition}[Width and universal covers]\label{def:width}
A convex body $K$ is a compact convex set with nonempty interior.
Its \emph{support function} is $h_K(w)=\max_{z\in K}\ip zw$.
The \emph{width} in a unit direction $w$ is
$h_K(w)+h_K(-w)$, the distance between the two supporting hyperplanes
normal to $w$. We say that $K$ has \emph{constant width one} if this
sum is one for every unit $w$. A set $C$ is a \emph{universal cover}
if for every set $X$ of diameter one there is a congruent copy of
$C$ containing $X$.
\end{definition}

\begin{definition}[Simplex, roots and placements]\label{def:roots}
Put $N=d+1$, let $e_0,\ldots,e_d$ be the standard basis of $\R^N$
and put $\one=(1,\ldots,1)^T$. We use the regular simplex
\[
 V=\one^\perp\subset\R^N,\qquad
 q_i=e_i-\tfrac1N\one,\qquad \Delta=\operatorname{conv}\{q_0,\ldots,q_d\}
 \subset V.
\]
For $i\ne j$ its unit edge directions, or \emph{normalized roots of
type $A_d$}, are
\begin{equation}\label{eq:roots}
 \alpha_{ij}=\frac{q_i-q_j}{\sqrt2}=\frac{e_i-e_j}{\sqrt2}.
\end{equation}
We call the $n=\binom N2=d(d+1)/2$ roots with $i<j$ positive.
A \emph{placement} is an orthogonal isomorphism $A:V\to\R^d$.
The space $\Orth$ of placements is a copy of $O(d)$. Superscript
$T$ denotes the Euclidean adjoint.
\end{definition}

\begin{definition}[The polytope $C_d$]\label{def:polytope}
For $L\subset V$ write $L^\circ=\{y\in V:\ip y z\le1\ \text{for all }z\in L\}$.
We use the normalization
\begin{equation}\label{eq:cover-polytope}
 C_d=\frac1{\sqrt2}(\Delta-\Delta)^\circ
   =\{y\in V:|\ip y{\alpha_{ij}}|\le\tfrac12\ \text{for all }i<j\}.
\end{equation}
\end{definition}

Indeed, the difference body $\Delta-\Delta=\{x-y:x,y\in\Delta\}$
is the convex hull of the vectors $\sqrt2\,\alpha_{ij}$ for $i\ne j$.
Each defining inequality gives a facet, since at $\alpha_{ij}/2$
the corresponding upper bound is attained and all the other
nonparallel inequalities are strict. The facets in each pair are
therefore one unit apart.

\begin{definition}[Agreement]\label{def:agreement}
Let $f:S^{d-1}\to\R$ be odd. We say that a placement $A$ is a
\emph{solution for $f$} if $f$ agrees with a linear functional
on the placed roots. Equivalently, there must be a vector $b\in\R^d$
such that
\begin{equation}\label{eq:agreement}
 f(A\alpha_{ij})=\ip b{A\alpha_{ij}}\qquad (i<j).
\end{equation}
Oddness gives the equations for $i>j$ as well. For a polynomial
we use this terminology for its restriction to the sphere.
\end{definition}

\begin{theorem}[Polynomial counterexamples]\label{thm:main}
For each $d>3$ there is an odd real polynomial $F$ on $\R^d$ of
degree at most $6n-3=3d(d+1)-3$ such that no placement $A$ and
vector $b$ satisfy \eqref{eq:agreement} for $f=F$.
\end{theorem}

\subsection{The geometric implication}
Suppose $K$ has constant width one. Then $h_K-\tfrac12$ is odd on
the sphere. For each positive root $\alpha$, containment in $A C_d+b$
requires
\[
 h_K(A\alpha)\le\tfrac12+\ip b{A\alpha},\qquad
 h_K(-A\alpha)\le\tfrac12-\ip b{A\alpha}.
\]
Both sides sum to one, so both inequalities must be equalities.
Conversely, the inequalities for all roots suffice for containment by
\eqref{eq:cover-polytope}. Thus the possible translations $b$ are
exactly the vectors in \eqref{eq:agreement} for $f=h_K-\tfrac12$.

The following standard construction lets us start with any smooth
odd function. See \cite[Proposition~1]{Kuperberg1999} and
\cite[Lemma~8]{Chen2026}.

\begin{lemma}\label{lem:support}
If $f:S^{d-1}\to\R$ is smooth and odd, then for every sufficiently
small $\delta>0$ the function $\tfrac12+\delta f$ on the sphere is the
support function of a convex body of constant width one.
\end{lemma}
\begin{proof}
Extend the function by positive homogeneity, setting $h(0)=0$ and
\[
 h(w)=\tfrac12\norm w+\delta g(w),\qquad
 g(w)=\norm w f(w/\norm w)\qquad(w\ne0).
\]
On the unit sphere the Hessian of $\tfrac12\norm w$ is
$\tfrac12(I-ww^T)$, and the Hessian of $g$ is bounded. Both
Hessians annihilate $w$ by homogeneity. On $w^\perp$ the first
Hessian is half the identity, so for small $\delta$ the sum is
positive definite there. Thus $\nabla^2h$ is positive semidefinite
on the sphere and, by scaling, everywhere off the origin. On a line through zero in
unit direction $w$, the function is piecewise linear with an increase
in slope of $h(w)+h(-w)=1$ at zero. Thus $h$ is convex on every line.

Take $K=\{z:\ip z w\le h(w)\ \text{for all unit }w\}$. Choosing
$\delta$ small enough that $h$ is positive on the sphere, we see
that $K$ contains a ball of positive radius and is bounded.
For $w\ne0$, the supporting inequality for the convex function $h$
and Euler's identity give
\[
 h(y)\ge h(w)+\ip{\nabla h(w)}{y-w}=\ip{\nabla h(w)}y .
\]
So $\nabla h(w)$ belongs to $K$ and attains the bound in direction $w$.
This proves $h_K=h$, and oddness of $f$ gives the required width.
\end{proof}

\begin{proof}[Proof of \Cref{thm:cover} assuming \Cref{thm:main}]
Apply \Cref{lem:support} to the restriction of the polynomial in
\Cref{thm:main}. Containment in $A C_d+b$ would give agreement
for that polynomial with the vector $b/\delta$.
Finally, a body of constant width one has diameter one. Any two of
its points are at distance at most one by projecting onto their
line, and support points in opposite directions are at least one
unit apart. This proves the assertion about universal covers.
\end{proof}

\subsection{The polynomials we use}
From now on $d\ge4$. Write the first four real coordinates of
$\R^d$ as two complex coordinates. All inner products are real.

\begin{definition}[Circle action and invariant polynomials]\label{def:circle}
Let $E_1,E_2$ be the two complex coordinate planes and $E_0$ their
orthogonal complement, so that
$\R^d=E_1\oplus E_2\oplus E_0=\C\oplus\C\oplus\R^{d-4}$.
The circle acts by
\begin{equation}\label{eq:circle}
 h_\theta(z_1,z_2,t)=(e^{i\theta}z_1,e^{2i\theta}z_2,t).
\end{equation}
Let $\Pol$ be the real vector space of odd polynomials of degree
at most $6n-3$ invariant under all $h_\theta$. Two elements of
$\Pol$ used throughout the proof are
\begin{equation}\label{eq:seed}
 Q=\RePart(z_1^2\overline z_2),\qquad
 H=|z_1|^2\ImPart(z_1^2\overline z_2).
\end{equation}
\end{definition}

\begin{definition}[Exceptional placements]\label{def:exceptional}
A placement is \emph{exceptional} if some root lies in $E_1$ or $E_2$
after applying the placement. We write
\[
 \Exc=\{A\in\Orth:A\alpha_{ij}\in E_1\cup E_2
                          \text{ for some }i<j\}.
\]
\end{definition}

The set $\Exc$ is compact, being a finite union of closed subsets of
$\Orth$. It is precisely where one of the root orbits contains a pair
of antipodes. Indeed, $h_\theta w=-w$ forces the fixed component of
$w$ to vanish. If both complex coordinates are nonzero it would
require $e^{i\theta}=e^{2i\theta}=-1$, which is impossible.
Conversely, $h_\pi$ reverses $E_1$ and $h_{\pi/2}$ reverses $E_2$.

We prove the following more precise version of \Cref{thm:main}.

\begin{theorem}\label{thm:perturbative}
Fix $d\ge4$ and a norm on $\Pol$. For every sufficiently small
nonzero real $\eps$ and every $\eta>0$ there exists $R\in\Pol$
with $\norm R<\eta$ such that
\[
                         F=Q+\eps H+R
\]
has no solution in $\Orth$.
\end{theorem}

We first show that polynomials with no solution outside $\Exc$
are dense in $\Pol$. We then show that $Q+\eps H$ has no solution in
$\Exc$ and that this property persists under small perturbations.
The choice of $R$ is by density. We obtain no explicit coefficients
for $R$ and do not prove that $R=0$ works in every dimension.

\section{Agreement outside the exceptional set}\label{sec:generic}

\begin{proposition}\label{prop:generic}
The polynomials in $\Pol$ with a solution in $\Orth\setminus\Exc$
form a semialgebraic set of dimension at most
$\dim\Pol-1$. Its complement is dense in $\Pol$.
\end{proposition}

We adapt the interpolation argument of Makeev and Chen
\cite[proof of Theorem~2(ii) and Proposition~13]{Chen2026}.
First we count the independent values an invariant odd polynomial
can take at a given placement. The key estimate,
\Cref{lem:stratum}, relates this count to the dimension of the set
of placements with the same orbit relations.

\subsection{Dimension and interpolation}
We use real semialgebraic dimension. Recall that a semialgebraic set
is a finite Boolean combination of sets given by real polynomial
equalities and inequalities. Its dimension is the largest dimension
of a cell in a semialgebraic cell decomposition. We use
$\dim\varnothing=-\infty$. Images under semialgebraic maps are
semialgebraic, dimensions add for products, and the dimension of a
finite union is the largest dimension of its members. A subset of
a vector space of smaller semialgebraic dimension has empty interior.
See \cite[Sections 2.2 and 2.8]{BCR1998}.

We will repeatedly use the following consequence of Hardt's
triviality theorem \cite{Hardt1980}. If $\pi:X\to Y$ is continuous
and semialgebraic and its nonempty fibers have dimensions between
$r$ and $s$, then
\begin{equation}\label{eq:fibers}
 \dim\pi(X)+r\le \dim X\le \dim\pi(X)+s.
\end{equation}
Indeed, $\pi(X)$ has a finite semialgebraic partition over each
piece of which the map is semialgebraically equivalent to a product
projection. Apply the product and union rules.

\begin{lemma}[Interpolation on orbits]\label{lem:interpolation}
Let $w_1,\ldots,w_m$ be unit vectors with $m\le n$. If the $2m$
points $\pm w_1,\ldots,\pm w_m$ lie on distinct circle orbits,
then the values $F(w_1),\ldots,F(w_m)$ can be prescribed arbitrarily
for $F\in\Pol$.
\end{lemma}
\begin{proof}
The invariant polynomial map
\begin{equation}\label{eq:orbit-map}
 \Psi(z_1,z_2,t)=
 \bigl(t,|z_1|^2,|z_2|^2,\RePart(z_1^2\overline z_2),
                          \ImPart(z_1^2\overline z_2)\bigr)
\end{equation}
separates the orbits. Indeed, for two points with the same image
and $z_1\ne0$, rotate one point to match the first coordinates.
Equality of $z_1^2\overline z_2$ then forces the second coordinates
to agree. If $z_1=0$, the second coordinate can be rotated to any
other of the same modulus.

Choose a linear functional $L$ taking distinct values on the $2m$
images under $\Psi$. Each equality to be avoided excludes just one
proper hyperplane in the dual space. By univariate interpolation
there is a polynomial $P$ of degree at most $2m-1$ such that
$P(L(\Psi(\pm w_j)))=\pm a_j$ for the prescribed values $a_j$.
The odd part of $P\circ L\circ\Psi$ still takes these values and
is invariant. Its degree is at most $3(2m-1)\le6n-3$.
\end{proof}

\subsection{Counting the independent equations}
Write $e=(i,j)$ for an edge with $i<j$ and $\alpha_e=\alpha_{ij}$.

\begin{definition}[Signed orbit partition]\label{def:stratum}
For $A\notin\Exc$ put two edges in the same class if their images
under $A$ lie on the same circle orbit up to sign. Write $r(e)$
for the lexicographically first edge in the class of $e$, and
record the sign $\sigma_e\in\{1,-1\}$ for which
\[
                 A\alpha_e=\sigma_e h_\theta A\alpha_{r(e)}
                  \quad\text{for some }\theta.
\]
The sign is unique because no orbit in question contains antipodes.
A \emph{stratum} $Z$ consists of all nonexceptional placements
with exactly the same partition and signs. Write $m$ for the
number of classes on $Z$.
\end{definition}

There are finitely many strata. Each is semialgebraic, since all
orbit relations and their negations can be tested by comparing
values of $\Psi$ in \eqref{eq:orbit-map}. Each is preserved by
$A\mapsto h_\theta A$.

\begin{definition}[Compatible linear and quadratic forms]\label{def:compatible}
Let $\Sym(V)$ denote the self-adjoint operators on $V$. For a
stratum $Z$ put
\begin{align*}
 L_Z&=\{c\in V:\ip c{\alpha_e}=\sigma_e\ip c{\alpha_{r(e)}}
                                     \ \text{for every }e\},\\
 \mathscr S_Z&=\{B\in\Sym(V):\ip{\alpha_e}{B\alpha_e}
             =\ip{\alpha_{r(e)}}{B\alpha_{r(e)}}\ \text{for every }e\}.
\end{align*}
\end{definition}

The signs disappear in the second line because quadratic forms are
even. We started with $n$ equations and $n$ parameters. On $Z$ we
have only $m$ independent values to prescribe. The next lemma shows
that the number of free parameters drops by at least $n-m$ as well.

\begin{lemma}[Dimension of a stratum]\label{lem:stratum}
For every nonempty stratum $Z$ with $m$ classes,
\begin{equation}\label{eq:stratum-bound}
                         \dim Z+\dim L_Z\le m .
\end{equation}
\end{lemma}

\begin{proof}[Proof of \Cref{prop:generic} assuming \Cref{lem:stratum}]
Fix a nonempty stratum $Z$ and $A\in Z$. Pulling $b$ back by $A$
turns \eqref{eq:agreement}
into the equations $F(A\alpha_e)=\ip c{\alpha_e}$ with $c=A^Tb$.
By oddness and invariance these equations force $c\in L_Z$.
Conversely, for $c\in L_Z$ the equations on the $m$ representatives
imply all the others.

Evaluation on the representatives maps $L_Z$ injectively to $\R^m$,
since a form vanishing there vanishes on all roots and the roots
span $V$. By \Cref{lem:interpolation}, evaluation of $F$ at the
placed representatives maps $\Pol$ onto $\R^m$. Thus agreement at
$A$ imposes exactly $m-\dim L_Z$ independent linear conditions on
$F$. Consider the incidence set
\[
 \mathcal I_Z=\{(A,F)\in Z\times\Pol:A\text{ is a solution for }F\}.
\]
It is semialgebraic, since the $m$ representative values depend
polynomially on $(A,F)$ and must lie in the fixed linear image of
$L_Z$. By \eqref{eq:fibers} and \Cref{lem:stratum},
\[
 \dim\mathcal I_Z=\dim Z+\dim\Pol-m+\dim L_Z\le\dim\Pol .
\]

Now project $\mathcal I_Z$ to $\Pol$. Every nonempty fiber contains
the entire circle $(h_\theta A,F)$ through each of its points.
This circle has dimension one, even if some roots are fixed by the
action. Indeed, $h_\theta A=A$ forces $h_\theta=I$ because $A$ is
onto, and hence $e^{i\theta}=1$. The circle is semialgebraic since
the action is polynomial in $\cos\theta$ and $\sin\theta$.
By \eqref{eq:fibers} the projection has dimension at most
$\dim\Pol-1$. Taking the finite union over the strata proves the
proposition.
\end{proof}

\subsection{Recovering the parameters from a quadratic form}
The normalized roots determine a quadratic form uniquely. In fact,
the $d$ roots $\alpha_{0i}$, $1\le i\le d$, form a basis, and their
pairwise differences are roots. Knowing a quadratic form on these
vectors and their differences determines all mixed terms by
polarization. Since $\dim\Sym(V)=n$, the evaluation map
\[
 \Sym(V)\longrightarrow\R^n,\qquad
 B\longmapsto\bigl(\ip{\alpha_e}{B\alpha_e}\bigr)_e
\]
is an isomorphism. In particular,
\begin{equation}\label{eq:Sdim}
                      \dim\mathscr S_Z=m,
\end{equation}
since one value can be chosen freely on each class.

To prove \eqref{eq:stratum-bound} we encode both a placement $A$
and a vector $c\in L_Z$ in a form in $\mathscr S_Z$. Start with
an operator that is scalar on each of the two rotating planes.
This loses the angle in each plane. We compensate by allowing
the two eigenvalues to vary independently.

\begin{lemma}[Rank-one perturbations]\label{lem:spectral}
For $\lambda=(\lambda_1,\lambda_2)\in(0,1)\times(2,3)$ put
\[
 D_\lambda=\lambda_1 I_{E_1}\oplus\lambda_2 I_{E_2}
       \oplus\diag(2j+2)_{1\le j\le d-4}.
\]
The last block acts on $E_0$ and is absent if $d=4$.
For $A\in\Orth$ and $c\in V$ with $\norm c<1$, every fiber of
\begin{equation}\label{eq:spectral-map}
 (A,\lambda,c)\longmapsto B=A^TD_\lambda A+cc^T
\end{equation}
has dimension at most two. Here $cc^T$ sends $w$ to $\ip c w\,c$.
\end{lemma}
\begin{proof}
Fix $B$ and put $S=A^TD_\lambda A$. We first show that $B$
leaves only finitely many choices for $\lambda$ and $c$.

Each of the two double eigenspaces of $S$ contains a nonzero
vector perpendicular to $c$. This vector remains an eigenvector
of $B$ with the same eigenvalue. Thus both $\lambda_1$ and
$\lambda_2$ belong to the spectrum of $B$. Fix one possible pair.
The characteristic polynomial of $S$ is now known.

Let $P_\beta$ denote orthogonal projection onto the
$\beta$-eigenspace of $B$. Since $tI-S=tI-B+cc^T$, the rank-one
determinant identity $\det(I+uv^T)=1+v^Tu$ gives
\begin{equation}\label{eq:secular}
 \frac{\det(tI-S)}{\det(tI-B)}
   =1+c^T(tI-B)^{-1}c
   =1+\sum_{\beta\in\spec B}\frac{\norm{P_\beta c}^2}{t-\beta}.
\end{equation}
This identity holds for $t\notin\spec B$, and the sum runs over
distinct eigenvalues. Multiply by $t-\beta$ and let $t$ tend to
$\beta$. The left side thus determines $\norm{P_\beta c}^2$,
which leaves at most two choices in a one-dimensional eigenspace.

Suppose $\beta$ is a repeated eigenvalue of $B$. Its eigenspace
contains a nonzero vector perpendicular to $c$, so $\beta$ is also
an eigenvalue of $S$. Orthogonal projection from the $\beta$-eigenspace
of $B$ to that of $S$ is injective. Indeed, a vector in the kernel
is orthogonal to the $\beta$-eigenspace of $S$. Every other eigenvalue
of $S$ differs from $\beta$ by more than one. Thus a nonzero vector
$w$ in the kernel would satisfy
\[
 \norm{(S-\beta I)w}>\norm w.
\]
But $(S-\beta I)w=-cc^Tw$ has norm at most $\norm c^2\norm w<\norm w$.
Thus $\beta$ has at least the same multiplicity in $S$ as in $B$.
The quotient in \eqref{eq:secular} has no pole there, forcing
$P_\beta c=0$. This proves the asserted finiteness.

For each choice, $S=B-cc^T$ is fixed. If $A_0^T D_\lambda A_0=S$,
all solutions are $A=U A_0$ with $U$ orthogonal and commuting with
$D_\lambda$. Such $U$ act independently on its eigenspaces, so they
form a group isomorphic to
$O(2)\times O(2)\times\{\pm1\}^{d-4}$, of dimension two.
A finite union of these families has dimension at most two.
\end{proof}

\begin{proof}[Proof of \Cref{lem:stratum}]
Restrict \eqref{eq:spectral-map} to $A\in Z$ and $c\in L_Z$ with
$\norm c<1$. Its image lies in $\mathscr S_Z$. Indeed, $D_\lambda$
commutes with the circle action, so the first summand has equal
quadratic values within each class. The second summand has values
$\ip c{\alpha_e}^2$, also constant on classes by the definition of
$L_Z$. By \eqref{eq:fibers}, \eqref{eq:Sdim} and \Cref{lem:spectral},
\[
 \underbrace{\dim Z+2+\dim L_Z}_{\text{domain}}
     \le \underbrace{m}_{\text{image bound}}
          +\underbrace{2}_{\text{fiber bound}} .
\]
Here the open unit ball in $L_Z$ has the full dimension of $L_Z$.
Thus the auxiliary norm restriction places no bound on the linear
functional in \eqref{eq:agreement}. Cancelling the two dimensions
proves \eqref{eq:stratum-bound}.
\end{proof}

\section{A test for agreement from the circle action}\label{sec:cubic}

The dimension argument leaves us with the compact set $\Exc$.
We will construct a linear functional $\Lambda_A$ on odd functions
which vanishes whenever there is agreement at $A$. It will also
vanish on $Q$ for \emph{every} placement. Consequently, if
$A$ is a solution for $Q+\eps H$ with $\eps\ne0$, then
$\Lambda_A(H)=0$. This last condition is independent of $\eps$.

\subsection{The simplex frame and edge values}
\begin{definition}[Simplex frame]\label{def:frame}
For a placement $A$ set $p_i=Aq_i$. We call $(p_0,\ldots,p_d)$ the
\emph{simplex frame} of $A$. Write $\Pi=I_N-\one\one^T/N$ for the
orthogonal projection of $\R^N$ onto $V$.
\end{definition}

Since $q_i=\Pi e_i$ and $\sum_iq_iq_i^T=\Pi$, the frame satisfies
\begin{equation}\label{eq:frame}
 \sum_i p_i=0,\qquad
 \ip{p_i}{p_j}=\delta_{ij}-\tfrac1N,\qquad
 \sum_i p_ip_i^T=I_d .
\end{equation}
In particular, the columns of the matrix with rows $p_i^T$ are
orthonormal and have sum zero. The vertices $p_i$ have squared
length $d/(d+1)$. It is the differences $(p_i-p_j)/\sqrt2$ that
lie on the unit sphere.

\begin{definition}[Edge labels and residual]\label{def:residual}
The \emph{edge labels} of an odd function $f$ at $A$ form the
skew-symmetric matrix $Y_f(A)$ with zero diagonal and entries
\[
 Y_f(A)_{ij}=f\bigl((p_i-p_j)/\sqrt2\bigr)\qquad(i\ne j).
\]
We call labels \emph{exact} if they have the form $\rho_i-\rho_j$
for some $\rho\in\R^N$. Define the \emph{residual} by
\[
                       \mathcal R_f(A)=\Pi Y_f(A)\Pi .
\]
\end{definition}

\begin{lemma}\label{lem:exact}
A placement $A$ is a solution for $f$ if and only if $Y_f(A)$
is exact, or equivalently if and only if $\mathcal R_f(A)=0$.
\end{lemma}
\begin{proof}
Equation~\eqref{eq:agreement} gives $\rho_i=\ip b{p_i}/\sqrt2$.
Conversely, given exact labels, take $b=\sqrt2\,A\Pi\rho$.
Then $\ip b{A\alpha_{ij}}=\rho_i-\rho_j$.

For any skew-symmetric $Y$, take $\rho=Y\one/N$. Expanding the
two projections and using $\one^TY\one=0$ gives
\[
                 Y-\Pi Y\Pi=\rho\one^T-\one\rho^T .
\]
Thus zero residual implies exactness. Conversely, projection on
both sides kills every matrix of the displayed difference form.
\end{proof}

\subsection{The infinitesimal rotation}
\begin{definition}[The functional $\Lambda_A$]\label{def:Lambda}
Let $J$ be the derivative of $h_\theta$ at $\theta=0$, so that
$J(z_1,z_2,t)=(iz_1,2iz_2,0)$. Set
\begin{equation}\label{eq:Lambda}
 X(A)_{ij}=\ip{p_i}{Jp_j},\qquad
 \Lambda_A(f)=\sum_{i<j}X(A)_{ij}Y_f(A)_{ij}.
\end{equation}
\end{definition}

Since $J$ is skew-symmetric, so is $X(A)$. Its row sums vanish by
\eqref{eq:frame}. Thus exact labels give
\begin{equation}\label{eq:exact-Lambda}
 \Lambda_A(f)=\sum_{i<j}X(A)_{ij}(\rho_i-\rho_j)
             =\sum_i\rho_i\sum_j X(A)_{ij}=0 .
\end{equation}
The product in \eqref{eq:Lambda} is unchanged when $i$ and $j$
are exchanged. We may therefore orient each edge either way.

\begin{lemma}[Cubic identity]\label{lem:annihilator}
At every placement $A$, $\Lambda_A(Q)=0$.
\end{lemma}
\begin{proof}
Write $Q(w)=T(w,w,w)$ with $T$ symmetric and trilinear. Since
$\ip{\nabla Q(a)}b=3T(a,a,b)$, expansion gives
\begin{equation}\label{eq:cubic-expansion}
 Q(a-b)=Q(a)-Q(b)-\ip{\nabla Q(a)}b+\ip a{\nabla Q(b)} .
\end{equation}
Take $a=p_i$, $b=p_j$. The first difference is exact. The two
mixed terms combine into a sum over ordered pairs by skew-symmetry
of $X(A)$. Accounting for the root normalization gives
\begin{align*}
 2\sqrt2\,\Lambda_A(Q)
 &=\sum_{i,j}X(A)_{ij}\ip{p_i}{\nabla Q(p_j)}
   =\sum_j\ip{Jp_j}{\nabla Q(p_j)}=0.
\end{align*}
Here $\sum_i X(A)_{ij}p_i=Jp_j$ by \eqref{eq:frame}. Each final
summand is the derivative at zero of the constant function
$\theta\mapsto Q(h_\theta p_j)$.
\end{proof}

The proof applies to every invariant homogeneous cubic. In particular
the imaginary part of $z_1^2\overline z_2$ would give zero in this
test as well. Multiplication by $|z_1|^2$ weights its edge values
differently. This is the reason for the quintic $H$ in \eqref{eq:seed}.

\subsection{What agreement for the cubic implies}
Write $z_1=x+iy$ and $z_2=u+iv$, so that
\begin{equation}\label{eq:real-seed}
 Q=(x^2-y^2)u+2xyv,\qquad
 H=(x^2+y^2)\bigl(2xyu-(x^2-y^2)v\bigr).
\end{equation}

\begin{definition}[Coordinate columns]\label{def:columns}
In a simplex frame let $x,y,u,v\in\R^N$ be the columns recording
these four coordinates of $p_i$. Products of columns are entrywise,
so $(xy)_i=x_i y_i$. Write
\[
 P=\begin{bmatrix}x & y & u & v\end{bmatrix},\qquad
 G=\begin{bmatrix}2(xu+yv)&2(xv-yu)&x^2-y^2&2xy\end{bmatrix}.
\]
The rows of $G$ record the four possibly nonzero coordinates of
$\nabla Q(p_i)$.
\end{definition}

\begin{lemma}[Symmetry of the gradient coefficients]\label{lem:gradient}
If $A$ is a solution for $Q$, then
\begin{equation}\label{eq:gradient-matrix}
                    G=PS,\qquad S=S^T=P^TG .
\end{equation}
In particular each gradient column belongs to the span of
$x,y,u,v$, and the coefficient of column $a$ in gradient column $b$
equals the coefficient of column $b$ in gradient column $a$.
\end{lemma}
\begin{proof}
We have $P^TP=I_4$ and $\Pi P=P$ by \eqref{eq:frame}. Also
$\Pi G=G$, since mixed products of orthogonal columns have zero sum
and $\sum_i(x_i^2-y_i^2)=1-1=0$. Thus \eqref{eq:cubic-expansion}
and \Cref{lem:exact} give
\[
            0=2\sqrt2\,\mathcal R_Q(A)=PG^T-GP^T .
\]
Multiplying on the right by $P$ yields $G=P(G^TP)$, and multiplying
this equality on the left by $P^T$ gives $P^TG=G^TP$.
\end{proof}

\section{The exceptional placements}\label{sec:exceptional}

We will prove the implication
\begin{equation}\label{eq:exceptional-target}
        A\in\Exc,\quad \mathcal R_Q(A)=0
              \quad\Longrightarrow\quad \Lambda_A(H)\ne0 .
\end{equation}
The main point is that, after a circle rotation, the columns $x$
and $y$ have disjoint supports. This reduces the evaluation of the
quintic to two sums.

\subsection{One calculation for the two planes}
Relabeling the vertices and replacing $A$ by $h_\theta A$ preserve
both agreement for $Q$ and the value of $\Lambda_A(H)$. For the
first operation this follows by reindexing the unoriented edge sum.
For the second, $Q,H$ are invariant and $h_\theta$ commutes with $J$.

\begin{lemma}\label{lem:common}
Suppose $A$ is an exceptional solution for $Q$. After the
operations above, there are real numbers $\tau,\omega$ such that
\begin{equation}\label{eq:common}
         xy=\tau x,\qquad xv=\omega x,\qquad yv=\omega y+\tau v .
\end{equation}
\end{lemma}
\begin{proof}
Label the exceptional edge $(0,1)$. When $A\alpha_{01}=\pm e$ for
a unit coordinate vector $e$, the corresponding column is
$\pm\alpha_{01}$. Indeed, its $i$th entry is
$\ip{p_i}e=\ip{q_i}{A^Te}=\pm\ip{q_i}{\alpha_{01}}$.
Orthogonality forces every other column to have equal entries at
$0$ and $1$.
We use the symmetry of $S$ in \eqref{eq:gradient-matrix}, indexing
its rows and columns by $x,y,u,v$.

\smallskip
\noindent\emph{The edge lies in $E_1$.}
Rotate it onto the $x$-axis. Set $\tau=y_0$ and $\omega=v_0$.
As $x$ is supported on $\{0,1\}$, we have $xy=\tau x$, $xv=\omega x$
and $xu=u_0x$. Subtract rows $0$ and $1$ in $G=PS$ and divide by
$x_0-x_1$. This gives the $x$-row of $S$ as
$(2u_0,2\omega,0,2\tau)$. By symmetry the $x$-column gives
\[
                 xu+yv=u_0x+\omega y+\tau v .
\]
Cancelling $xu=u_0x$ gives the last identity of \eqref{eq:common}.

\smallskip
\noindent\emph{The edge lies in $E_2$.}
Rotate it onto the $v$-axis. This time subtracting the two rows
and dividing by $v_0-v_1$ gives the $v$-row of $S$ as
$(2y_0,2x_0,0,0)$. The $v$-column therefore gives
\[
                           xy=y_0x+x_0y .
\]
At index $0$ this says $x_0y_0=0$. We may arrange $x_0=0$,
since $h_{\pi/2}$ takes $(x,y,u,v)$ to $(-y,x,-u,-v)$ and
preserves the $v$-axis. Now $xy=y_0x$, and $v$ is supported on
$\{0,1\}$, where $x=0$ and $y=y_0$. These are \eqref{eq:common}
with $\tau=y_0$ and $\omega=0$.
\end{proof}

For both planes the remaining consequences of symmetry take the form
\begin{align}
 xu&\in\Span\{x,u\},\qquad yu\in\Span\{y,u\},
                                             \label{eq:spans}\\
 x^2-y^2&=2\ip{xu}u\,x-2\ip{yu}u\,y+\gamma u
                    \quad\text{for some }\gamma\in\R .
                                             \label{eq:squares}
\end{align}
Indeed, the last gradient column is $2\tau x$, so the last row of
$S$ is $(2\tau,0,0,0)$. In the first two gradient columns substitute
\eqref{eq:common} to obtain
\[
             2(xu+\omega y+\tau v),\qquad 2(\omega x-yu).
\]
Since the $v$-coefficients are $2\tau$ and $0$, both $xu$ and
$yu$ lie in $\Span\{x,y,u\}$. Moreover
$\ip{xu}y=\ip{yu}x=\ip{xy}u=\tau\ip x u=0$, proving
\eqref{eq:spans}. By symmetry the $u$-coefficients of these two
columns give the $x$- and $y$-coefficients of the third column
$x^2-y^2$. Its $v$-coefficient is zero, proving \eqref{eq:squares}.

\begin{lemma}[Disjoint supports]\label{lem:disjoint}
Under the hypotheses and normalization of \Cref{lem:common},
$\tau=0$. In particular $xy=0$.
\end{lemma}
\begin{proof}
Suppose $\tau\ne0$ and let $I=\{i:y_i=\tau\}$. By $xy=\tau x$,
the support of $x$ lies in $I$. At any such index the last identity
in \eqref{eq:common} gives $\omega\tau=0$, so $\omega=0$.
Now $yv=\tau v$ and $xv=0$. Since $v$ is a unit column, $I$ also
contains an index where $x_i=0$.

The column $u$ cannot be constant on $I$. Otherwise, on $I$ the
equation \eqref{eq:squares} would make
$x_i^2-2\ip{xu}u\,x_i$ constant. That constant would be zero
at the index where $x_i=0$. Yet the sum over $I$ is one, since
$x$ has norm one and sum zero and is supported on $I$.

By \eqref{eq:spans} write $yu=a y+b u$. On $I$ this reads
$(\tau-b)u_i=a\tau$. As $u$ is nonconstant there, $b=\tau$ and
$a=0$. Hence $yu=\tau u$, so $u$ too is supported on $I$.
Outside $I$ we now have $x_i=u_i=0$ and \eqref{eq:squares} reduces to
\[
                      -y_i^2=-2\tau y_i .
\]
Thus every entry of $y$ is $0$, $\tau$ or $2\tau$. This contradicts
the zero sum of the nonzero column $y$.
\end{proof}

\begin{lemma}[Values on the two supports]\label{lem:normal-form}
For an exceptional solution for $Q$ normalized as in \Cref{lem:common},
let $K_x=\supp x$ and $K_y=\supp y$, where the support of a column
is the set of its nonzero indices. The column $v$ is constant,
with value $\omega$, on $K_x\cup K_y$. There are nonzero constants
$U_x,U_y$ such that
\begin{equation}\label{eq:normal-uv}
 u_i=\begin{cases}
 U_x&i\in K_x,\\
 U_y&i\in K_y,\\
 0&\text{otherwise},
 \end{cases}
 \qquad x^2-y^2=\gamma u,\qquad \gamma=U_x-U_y\ne0.
\end{equation}
\end{lemma}
\begin{proof}
The assertion for $v$ follows from \eqref{eq:common} with $\tau=0$.
Summing \eqref{eq:squares} first over $K_x$ and then over $K_y$
gives
\[
             \gamma\sum_{i\in K_x}u_i=1,\qquad
             \gamma\sum_{i\in K_y}u_i=-1 .
\]
Indeed, the supports are disjoint and both $x$ and $y$ have sum
zero. In particular $\gamma\ne0$ and $u$ is nonzero somewhere on
each support.

By \eqref{eq:spans}, $xu$ is a linear combination of $x$ and $u$.
On $K_y$ the left side and $x$ vanish, so the coefficient of $u$
is zero. Thus $xu=U_x x$. The same argument gives $yu=U_y y$.
It follows that $u$ is constant on each support, and the sums above
show that both constants are nonzero. Since $x$ and $y$ are orthogonal
to $u$, the first two terms on the right of \eqref{eq:squares} now
vanish. This gives $x^2-y^2=\gamma u$, which also determines $u$
off the two supports. Taking the inner product with $u$ yields
$\gamma=U_x-U_y$.
\end{proof}

\subsection{The quintic calculation}
\begin{proposition}\label{prop:exceptional}
If $A$ is an exceptional solution for $Q$, then in the notation
of \Cref{lem:normal-form}
\[
                  \Lambda_A(H)=-\frac{\gamma U_xU_y}{\sqrt2}\ne0.
\]
\end{proposition}
\begin{proof}
Work in the frame of \Cref{lem:normal-form}. Partition the indices
into $K_x$, $K_y$ and their complement $K_0$. On an edge internal
to any one part, either the second complex coordinate of the
difference vanishes or the first does. Thus $H$ vanishes there.

For the remaining edges abbreviate $Y_H(A)_{ij}$ to $Y_{ij}$ and
write
\[
 X_{ij}=-x_i y_j+y_i x_j-2u_i v_j+2v_i u_j .
\]
We use \eqref{eq:real-seed} to evaluate $H$ on the differences.
Each value carries a factor $(\sqrt2)^{-5}=1/(4\sqrt2)$ from
normalization.

\smallskip
\noindent\emph{Edges between the two supports.}
For $i\in K_x$ and $j\in K_y$ the four coordinate differences are
$(x_i,-y_j,\gamma,0)$. By \eqref{eq:normal-uv},
$x_i^2+y_j^2=\gamma U_x-\gamma U_y=\gamma^2$. Hence
\[
 Y_{ij}=-\frac{\gamma^3 x_i y_j}{2\sqrt2},\qquad
 X_{ij}=-x_i y_j-2\omega\gamma .
\]
The term linear in $x_i y_j$ sums to zero since
$\sum_{K_x}x_i=\sum_{K_y}y_j=0$. The squared term gives
\begin{equation}\label{eq:cross-sum}
 \sum_{i\in K_x,\,j\in K_y} X_{ij}Y_{ij}
 =\frac{\gamma^3}{2\sqrt2}
     \sum_{i\in K_x}x_i^2\sum_{j\in K_y}y_j^2
 =\frac{\gamma^3}{2\sqrt2}.
\end{equation}

\noindent\emph{Edges from either support to $K_0$.}
For $i\in K_x\cup K_y$ and $j\in K_0$ the differences are
$(x_i,y_i,u_i,\omega-v_j)$. Now $x_i y_i=0$ and
$x_i^2-y_i^2=\gamma u_i$, so
\[
 Y_{ij}=-\frac{\gamma u_i(x_i^2+y_i^2)(\omega-v_j)}{4\sqrt2},
 \qquad X_{ij}=-2u_i v_j .
\]
The product separates into a factor depending on $i$ and one
depending on $j$. The latter sums to $-1$, since
$v_j(\omega-v_j)$ vanishes off $K_0$ and
$\sum_j v_j(\omega-v_j)=\omega\sum_j v_j-\sum_j v_j^2=-1$.
Thus
\begin{align*}
 \sum_{i\in K_x\cup K_y,\,j\in K_0}X_{ij}Y_{ij}
 &=\frac{\gamma}{2\sqrt2}
   \sum_{i\in K_x\cup K_y} u_i^2(x_i^2+y_i^2)
   \sum_{j\in K_0}v_j(\omega-v_j)\\
 &=-\frac{\gamma}{2\sqrt2}(U_x^2+U_y^2).
\end{align*}

Adding \eqref{eq:cross-sum} and using $\gamma=U_x-U_y$, we obtain
\[
 \Lambda_A(H)=\frac{\gamma}{2\sqrt2}
       \bigl((U_x-U_y)^2-U_x^2-U_y^2\bigr)
      =-\frac{\gamma U_xU_y}{\sqrt2}.
\]
All three factors are nonzero by \Cref{lem:normal-form}.
\end{proof}

\subsection{Completion of the proof}
\begin{proof}[Proof of \Cref{thm:perturbative,thm:main}]
For a compact set of placements $T$, the polynomials in $\Pol$ with
no solution in $T$ form an open set. Indeed, if $T$ is nonempty,
\Cref{lem:exact} characterizes this set by
\[
                       \min_{A\in T}\norm{\mathcal R_F(A)}>0 .
\]
For any matrix norm the minimum depends continuously on $F$, by
joint continuity of the residual and compactness of $T$.

Apply this observation first to the compact set
\[
                   T=\{A\in\Exc:\Lambda_A(H)=0\}.
\]
By \Cref{prop:exceptional}, $Q$ has no solution in $T$. The same
holds for $Q+\eps H$ for all sufficiently small $|\eps|$. For
$A\in\Exc\setminus T$ and $\eps\ne0$, \Cref{lem:annihilator} gives
\[
          \Lambda_A(Q+\eps H)=\eps\Lambda_A(H)\ne0 ,
\]
which rules out agreement by \eqref{eq:exact-Lambda}.

Fix such an $\eps\ne0$ and any $\eta>0$. We have shown that
$Q+\eps H$ has no solution in $\Exc$. Applying openness a second
time, now to $\Exc$, we find an open ball centered at $Q+\eps H$
of radius less than $\eta$ in which no polynomial has an exceptional
solution. By \Cref{prop:generic} this ball contains a polynomial
$F$ with no solution outside $\Exc$ either. Taking
$R=F-Q-\eps H$ proves \Cref{thm:perturbative}. Since $F\in\Pol$,
it has the degree bound asserted in \Cref{thm:main}.
\end{proof}

\end{document}